\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Depth and degree at any finite factor},
 pdfauthor={William Bergamo},
 pdfsubject={Research preprint. Not peer reviewed.},
 pdfkeywords={circuit depth, monotone arithmetic, Newton polytopes, degree lower bounds}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\allowdisplaybreaks[2]
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\Newt}{Newt}
\DeclareMathOperator{\conv}{conv}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 006 \quad / \quad RESEARCH PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Depth and degree at any finite factor\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 17 December 2026\par}
\end{center}
\begin{abstract}
We construct a family of bounded-width, bounded-occurrence CNFs
whose unweighted counts are easy to compute. Approximating the weighted
counts on all positive inputs within any finite factor requires linear
binary depth, $\Omega(n\log n)$ additions and exponential formula size
in positive rational arithmetic. We also relate the size of a monotone
numerator circuit to the degrees of both polynomials in a quotient.
The proof bounds how long a face can survive successive coordinate
restrictions. For the same family, uniform polynomial-size factor-two
approximation is equivalent to $\mathsf P=\mathsf{NP}$.
\end{abstract}

\section{A lower bound that does not require precision}

For a nonempty family $F\subseteq\{0,1\}^n$ define
\[
  Z_F(X)=\sum_{v\in F}X^v,\qquad
  X^v=\prod_i X_i^{v_i},\qquad h_F(y)=\max_{v\in F}v\cdot y.
\]
We work on \emph{all} strictly positive real inputs. An approximation
within a finite factor means that there exists $1\le K<\infty$ with
\begin{equation}\label{eq:finite}
          K^{-1}Z_F(X)\le R(X)\le K Z_F(X)
\end{equation}
wherever the rational function is defined. The factor may depend
on the entire circuit and the dimension. In particular all lower
bounds apply with $K=2$. There is no assumption of small relative
error.

A positive rational circuit has binary addition, multiplication
and division, input variables and positive real constants.
A monotone polynomial circuit uses addition and multiplication.
A formula has no reuse of an intermediate result. A signed tropical
circuit uses maximum, addition and subtraction. We will permit
arbitrary affine combinations of two wires in the depth result.
Binary depth counts all gates on a longest path above a leaf, including
linear gates. We do not count an unbounded affine layer as a single
binary gate.

\begin{theorem}[Finite distortion]\label{th:main}
There is a polynomial-time constructible sequence of nonempty
$F_n\subseteq\{0,1\}^n$, with membership specified by bounded-width,
bounded-occurrence CNFs of linear size, satisfying the following.
All asymptotics hold at every sufficiently large dimension.
\begin{enumerate}
\item Every positive rational circuit satisfying~\eqref{eq:finite}
has binary depth $\Omega(n)$ and uses $\Omega(n\log n)$ addition
gates. Every such formula has size $2^{\Omega(n)}$. There is
no degree restriction in this assertion. The same depth, maximum
gate and formula bounds hold for signed tropical computation of
$h_{F_n}$ with arbitrary real scalar weights and biases.
\item Suppose $P$ has monotone polynomial circuit size $s$,
$Q$ is any nonzero real \emph{polynomial}, and $P/Q$ satisfies
\eqref{eq:finite}. The coefficients of $Q$ may have arbitrary
signs. For $D=\deg Q$ and also for $D=\deg P$ one has
\begin{equation}\label{eq:trade}
     \log_2(s+2)\left(1+\log_2(1+D/n)\right)=\Omega(n).
\end{equation}
Consequently linear degree forces exponential size. Polynomial
degree forces size at least $2^{\Omega(n/\log n)}$. Polynomial
size requires degree at least $n\,2^{\Omega(n/\log n)}$.
\item The sequence can be chosen so that a uniform polynomial-size
positive rational circuit family for factor two exists if and
only if $\mathsf P=\mathsf{NP}$. Independently of that equality the unweighted
count $|F_n|$ is computable in deterministic polynomial time.
\end{enumerate}
\end{theorem}

We give more local versions of~\eqref{eq:trade}, including a bound
on the variation of a common factor if cancellation leaves low
degree. Converting a general positive circuit to a single quotient
produces a monotone numerator and denominator with linear overhead.
It may produce exponential degree. The bound concerns that
representation. It also applies directly to a reduced representation
if the reduced numerator has a small monotone circuit.

\medskip
\noindent\field{The distinction from counting}
The decision equivalence uses the result of Study~005~\cite{Study005}
for the forward construction. Its high-precision counterpart
concerns exact witness counts. No high-precision premise or counting
assumption is needed for either lower bound in Theorem~\ref{th:main}.
The lower bounds do not depend on the decision equivalence.

\medskip
\noindent\field{Methodology and AI assistance}
William Bergamo directed the investigation, designed and refined the
prompts, redirected the work when arguments began to repeat and requested
a broader literature review. OpenAI Astra assisted with developing the
mathematics, searching the literature, drafting the paper and writing
the tests and Lean proofs. This preprint has not been peer reviewed.
Section~\ref{sec:checksfinal} describes the partial Lean verification.

\subsection{The geometric condition}

For a nonempty polytope $A$, write $h_A$ for its support function
and $A^c$ for its face maximizing $c$. The Newton polytope
$\Newt P$ is the convex hull of exponents of all nonzero terms.
If $R=P/Q$ satisfies~\eqref{eq:finite}, then
\begin{equation}\label{eq:sum}
                 \Newt P=\conv F+\Newt Q
\end{equation}
where $+$ denotes Minkowski addition. To see this take
$X_i=2^{t y_i}$ with $y$ avoiding ties between distinct monomials
of each polynomial. For large $t$ the leading terms are unique,
the denominator is nonzero and the quotient is positive.
Dividing its base-two logarithm by $t$ and sending $t$ to infinity
gives $h_{\Newt P}(y)-h_{\Newt Q}(y)=h_F(y)$. Continuity gives
this equality everywhere. Support functions add under Minkowski
addition and determine compact convex sets.

An exposed face of a Minkowski sum is the sum of the corresponding
faces. Taking the convex hull of a union will be denoted by
$A\vee B$. To take an exposed face of $A\vee B$, keep the
maximizing child faces, taking their convex hull in case of a tie.
A linear projection distributes over both operations.
This is the circuit calculus used below.

A monotone polynomial circuit gives a polytope circuit with
operations $+$ and $\vee$ on point inputs, replacing multiplication
and addition respectively. There is no cancellation of terms.
A succession of face restrictions and coordinate projections
can be carried out in this circuit without increasing size or
depth, pruning unused children and projecting the input points.
If the original denominator is signed we project its polytope
directly. Projecting exponents by setting variables to one in a
signed polynomial could cancel terms.

\begin{definition}\label{def:fiber}
A binary family has the required fiber if a face of its convex
hull projects by keeping $m$ coordinates onto $\conv E$ for a set
$E\subseteq\{0,1\}^m$ with $|E|\ge2$ satisfying the following.
There are a real matrix $H$, a vector $a$ and $1\le d\le m$
with
\[
    Hx=a\quad(x\in E),\qquad
    z\in\ker H,\ z\ne0 \ \Longrightarrow\
       |\{i:z_i\ne0\}|\ge d .
\]
\end{definition}

The requirement on \emph{real} vectors matters. It controls
the differences of exponent vectors that never correspond to
binary witnesses. We construct examples with $m$, $d$ and
$\log_2|E|$ all of order $n$.

Apply the indicated face and projection to both sides of
\eqref{eq:sum}, and let $R$ be the resulting image of $\Newt Q$.
For any vertex $\beta$ of $HR$, further expose by $H^{\mathsf T}z$
where $z$ exposes $\beta$ in $HR$. This keeps the whole of $E$
and gives on the numerator side
\begin{equation}\label{eq:K}
   K=\conv E+R_\beta,\qquad R_\beta=\{x\in R:Hx=\beta\}.
\end{equation}
All differences of points of $K$ lie in $\ker H$. Every surviving
gate of a polytope circuit for $K$ has the same property. Indeed,
a translate of its polytope lies in $K$. Follow any path to the
output and at each sum fix a point of the other input. This
argument permits sharing, since a Minkowski sum allows independent
choices even when both inputs are the same polytope.

\section{Sparse integer checks with a large fiber}
\label{sec:checks}

We give details of a uniform construction to avoid an advice
parameter in the choice of a matrix. The ingredients are a
constant-degree expander built by the zig-zag product~\cite{RVW}
and local checks as in expander codes~\cite{SS}. We include the
needed estimates. The constants in this construction are very
large. They serve to exhibit one asymptotic family.

\subsection{The underlying walks}

Put $a=21$, $d_0=2^a$. On the vector space of $4a$ bits there is
a symmetric walk $B$ averaging $d_0$ translations, with norm at
most $1/100$ on the orthogonal complement of the constants.
Indeed choose the shifts independently and uniformly, with
repetition allowed. Each nonconstant character
$x\mapsto(-1)^{u\cdot x}$ has eigenvalue the average of $d_0$
independent fair signs. The chance of magnitude greater than
$1/100$ is at most $2\exp(-d_0/20000)$, by the exponential
moment bound $\cosh t\le e^{t^2/2}$ and Markov's inequality
on each tail. A union bound works since
$2d_0^4\exp(-d_0/20000)<1$. These characters together with
the constant form an orthogonal basis by pairing each sum with
a flipped bit. Fix the first successful list by finite search.
Each shift is its own inverse.

Begin with one vertex and $d_0^2$ indexed loops. At every stage
let $A$ be the symmetric transition matrix of the current
$d_0^2$-regular walk. Use ports for the outgoing choices and
record the reverse port of each step. The two-step walk has
$d_0^4$ ports per vertex, identified with $4a$ bits.
Let $J$ be the involution of vertex-port pairs taking a two-step
walk to its endpoint and reverse two-step port. Form the next walk
on vertex-port pairs by
\[
                       (I\otimes B)\,J\,(I\otimes B).
\]
Its $d_0^2$ ports specify two shifts. Reversing their order
gives the reverse port. This proves symmetry with all multiplicities.

Let $U$ be the isometric embedding as constants in each port
fiber and let $\Pi=UU^{\mathsf T}$. Then $U^{\mathsf T}JU=A^2$
by averaging over two-step choices. Consequently on the
orthogonal complement of the global constants the norm of
$\Pi J\Pi$ is at most $\lambda_0^2$ if $\lambda_0$ bounds the
corresponding norm of $A$. Write $I\otimes B=\Pi+D_0$ with
$\|D_0\|\le1/100$. The new norm there is at most
$\lambda_0^2+2/100+1/10000$. Starting with zero it stays below
$1/4$. The sizes obtained are $N=d_0^{4i}$, $i\ge0$.

Take the bipartite graph on two copies of $N$ vertices whose edges
are all length-ten walks, from a left start to a right endpoint.
All occurrences are separate. Its degree at either side is
$D=d_0^{20}=2^{420}$. Its normalized biadjacency is $A^{10}$,
so the norm on the complements of the constants is at most
$\lambda=4^{-10}$. Every incidence has a definite port on
each side.

\subsection{Local constraints over the integers}

Set $\ell=421=\lceil\log_2(D+1)\rceil$,
$r=\lfloor D/(8\ell)\rfloor$ and $\tau=1/\ell^2$. We have
$\lambda\le\tau/2$. Fix an $r$ by $D$ binary matrix such that
every set of at most $\tau D$ columns is independent over the
binary field. To see existence take a uniform matrix. A nonempty
set of columns sums to zero with probability $2^{-r}$. The
expected number of offending sets is at most
\[
           2^{-r+D\mathcal H(\tau)}<1 ,
\]
where $\mathcal H$ is binary entropy in bits. The usual binomial
sum bound follows by weighting terms of index $j\le\tau D$
by $\tau^j(1-\tau)^{D-j}\ge2^{-D\mathcal H(\tau)}$.
Here $\mathcal H(\tau)\le\tau\log_2(e/\tau)<20/\ell^2$
and $r\ge D/(16\ell)$. A fixed exhaustive search suffices.
Each of these sets of columns is also independent over
$\mathbb R$, by a square minor of odd determinant.

Put one variable on each of the $m=ND$ edge positions. Apply
the local matrix at every vertex, in the designated port order,
now taking the $r$ sums as \emph{ordinary integer} sums. Stack
the resulting maps to make $H$. For a nonzero vector in
$\ker H$ with support $S$, let $X,Y$ be the sets of vertices
it touches on the two sides. Each touched vertex has more than
$\tau D$ incident positions of $S$. On the other hand the number
of edges between $X$ and $Y$ is bounded using the normalized
biadjacency on the constant and mean-zero parts of their
indicator vectors. Thus
\[
  \tau D\max\{|X|,|Y|\}
       \le |S|\le
  D\left(\frac{|X|\,|Y|}{N}+\lambda\sqrt{|X|\,|Y|}\right).
\]
Division gives $\min\{|X|,|Y|\}\ge\tau N/2$ and hence
$|S|\ge\tau^2 m/2$. We may take $d=\lceil\tau^2m/2\rceil$.

\subsection{The binary family}

Take the graph of $x\mapsto Hx$ for every binary $x$ of length
$m$, writing each local sum in $\ell$ bits. This uses
$m+2rN\ell\le5m/4$ bits. There are at most $2^{m/4}$ output
patterns, so \emph{some} output $a$ has at least $2^{3m/4}$
preimages. Expose that output by giving its bit positions signs
$+1$ for ones and $-1$ for zeros, and the other positions weight
zero. Keeping the edge positions gives Definition~\ref{def:fiber}.
The large output fiber enters only the lower-bound proof.
The verifier works with all outputs.

The tables of ports at each successive size can be constructed
in polynomial time by two moves in the preceding table and the
two fixed shifts. Both preliminary finite searches are independent
of $N$. Membership involves local relations of constant size,
each converted to a CNF by excluding its invalid assignments.
Each position occurs in only a constant number of these relations.
The number of clauses is $O(m)$ and the width and occurrences
are bounded by absolute constants. The output bits are individually
functions of a constant number of input bits.

For a prescribed length budget use the largest fitting size and
pad with zeros. Consecutive sizes have a fixed ratio, so $m$
remains proportional to the budget for all sufficiently large
budgets. Very small dimensions can use a singleton. This also
allows the graph to occupy a fixed fraction of a larger family.

\section{Linear depth without a degree restriction}
\label{sec:depth}

\begin{lemma}[Survival under coordinate restrictions]\label{lem:depth}
Let $K$ be as in~\eqref{eq:K}. If a binary polytope circuit over
$\vee,+$ with point inputs has depth $h$ and outputs $K$, then
for each integer $t\ge0$ with $2^t<|E|$,
\begin{equation}\label{eq:lean}
             (2m)^t\le 4^h(2m-d)^t .
\end{equation}
This holds for arbitrary real point inputs, even when the circuit
shares intermediate results.
\end{lemma}
\begin{proof}
At each step choose an independent uniform coordinate among the
$m$ positions. Maximize or minimize this coordinate according to
which of its two values is now more frequent among the remaining
members of $E$. Fix any rule for ties. If only one value occurs,
retain it. A binary set keeps at least half its members. Take
the corresponding face of every gate, including gates no longer
needed higher up. Successive faces of the output agree with
this calculation after discarding children lost at earlier
unions. In particular a sum keeps both child faces and a union
keeps at most the convex hull of the two current child faces.

Let $I_g(j)$ indicate that the face of gate $g$ after $j$ steps
contains more than one point. Put $\rho=d/m$. If both children
are points but $g$ still varies, it must be a segment with the
two points as endpoints. They differ on at least $d$ coordinates.
Whichever sign is chosen, a fresh coordinate separates them
with probability at least $\rho$. A point always remains a point.
If either child varies, use the upper bound one for a still
varying parent. Thus for children $a,b$,
\[
 \mathbb E[I_g(j+1)\mid\text{history}]
 \le (1-\rho) I_g(j)+\rho\big(I_a(j)+I_b(j)\big).
\]
No independence between gates is required. With $h_g$ the
depth up to the gate, induction on $j$ gives
\[
           \mathbb E I_g(j)\le4^{h_g}(1-\rho/2)^j.
\]
It holds at $j=0$ and at leaves. For an internal gate the two
children contribute at most $2\rho/4$ times the common bound
for their parent at the preceding step.

After $t$ steps at least two members of $E$ remain. Their convex
hull is still a Minkowski summand of the current output face,
so the output indicator is one. Rearrangement gives~\eqref{eq:lean}.
\end{proof}

Taking $t=\lceil\log_2|E|\rceil-1$ gives
$h\ge td/(2m\ln4)$. On the fibers of Section~\ref{sec:checks}
this is $\Omega(m)$.

\medskip
\noindent\field{Signed tropical gates}
A circuit computing a homogeneous support function can first
lose its affine offsets by evaluating at $ty$, dividing by $t$
and letting $t\to\infty$ at every wire. Represent each remaining
wire as a difference of two support functions. A linear combination
of two wires takes the appropriate scaled sums of their positive
and negative parts, reversing the two for a negative coefficient.
The maximum of $h_A-h_B$ and $h_C-h_D$ is
\[
                 h_{(A+D)\vee(C+B)}-h_{B+D}.
\]
Scalings of nonnegative size can be passed to the point inputs
after unfolding. Thus a depth-$h$ circuit gives a pair of
polytope expressions of depth at most $2h$ and point inputs,
allowing an arbitrary increase in size for this argument.
The first polytope equals the second plus the target by support
equality. Taking the faces in Section~1 and applying
Lemma~\ref{lem:depth} proves the depth assertion.

\medskip
\noindent\field{Positive rational gates}
Take $\lim_{t\to\infty}t^{-1}\log_2 R(2^{ty})$ gate by gate.
Constants give zero, products and divisions become sums and
differences, and additions become maxima since the error against
the larger log is at most one before division by $t$.
The bound~\eqref{eq:finite} forces output $h_F$.
This conversion does not increase depth or formula size.
It also preserves the number of addition gates as the number of
maxima.

\subsection{Expressions without reuse}

We supply a balancing argument because a depth lower bound alone
would allow a long thin formula. Every binary signed tropical
formula on $L$ leaves can be evaluated by a binary circuit of
depth $O(\log(L+1))$. Unary affine gates can be combined or
counted with a dummy leaf. Minimum is available by negation.

Along a path with one subtree treated as a variable $z$, each
ancestor is a unary operation involving the sibling value.
It has the form
\[
            z\longmapsto
            \min\{U,\max\{L_0,az+b\}\},\qquad L_0\le U,
\]
where $a$ is a fixed real, the other parameters may be wires
and either bound may be absent. Such maps compose at constant
depth in their parameters. For $g\circ f$ the new affine part
is the composition of the affine parts. The new endpoints are
the images under $g$ of the two endpoints for $f$, reversing
order if the slope of $g$ is negative. This follows by truncating
the line on its two sides and then truncating its image again.
For a zero outer slope use the constant value. Missing bounds
are treated by their limits, which only requires omitting
operations or using a finite endpoint. No variable slope
multiplication is used.

Descend to a subtree of size between $L/3$ and $2L/3$, using
leaf count. For $L\ge2$ one can follow a child larger than
$2L/3$ until there is none, then take the larger child.
Recursively evaluate this subtree and all siblings along its
path. Compose the unary maps for those siblings by a tree in
path order, giving a sibling of size $w$ distance
$O(1+\log_2(L/w))$ from the root of the composition.
For clarity, at any interval of total weight $W$, put the
first item crossing $W/2$ alone between the left and right
subintervals and recurse on those subintervals. Each remaining
subinterval has weight at most $W/2$ and the three compositions
cost constant depth. The bound follows. Apply the composite to
the selected subtree.

Every recursive call has at most $2L/3$ leaves. Along any
dependency path the successive logarithms of parent-to-child
size ratios telescope, and the number of calls is $O(\log(L+1))$.
The claimed depth follows. Therefore either kind of formula
in Theorem~\ref{th:main} has $2^{\Omega(n)}$ leaves.
The same reasoning bounds the number of input-to-output wire
paths of a circuit by unfolding it, with duplicate wires counted
separately. This path count can be exponential in a small DAG.

\subsection{What was checked in Lean}

The finite version~\eqref{eq:lean} is the theorem
\texttt{FaceDepth.depth\_inequality} in
\texttt{FaceDepth.lean}, checked with Lean 4.19 and Mathlib.
The expression tree uses finite sets of real vectors, union and
pairwise addition. These give exactly the same support functions
as convex hull and Minkowski addition. A DAG unfolds to a tree
of the same depth. The hypothesis on the root set requires
every distinct pair to differ on at least $d$ coordinates.
The other geometric hypothesis is equality of support functions
with $E$ plus a nonempty finite set. Every polytope summand
can be represented by its finite vertex set.

The proof checks that support equality passes to coordinate
faces, proves the finite recurrence and keeps a majority of
witnesses at each step. The reported axioms are propositional
extensionality, classical choice and quotient soundness.
The construction of the checks, the circuit conversions,
the formula balancing and the degree result below are written
arguments outside this formalization.

\section{How much exponent variation a small numerator needs}
\label{sec:degree}

Use the circuit for $K$ from~\eqref{eq:K} obtained from a
monotone polynomial numerator. Its input points have integer
coordinates. Count all gates including leaves in $s$, which
changes the asymptotic bounds by at most a constant factor
for a connected binary circuit.

\subsection{A translation-invariant measure}

For each fixed $\sigma\in\{-1,1\}^m$ and nonempty polytope $A$
put
\[
  w_\sigma(A)=\max_{x\in A}\sum_i\sigma_i x_i
                   -\sum_i\min_{z\in A}\sigma_i z_i .
\]
This is monotone under inclusion, additive under Minkowski
addition and invariant under translation. For the all-positive
sign on a Newton polytope it gives total degree after removing
all common variable powers.

If $A$ is a lattice polytope with differences in $\ker H$
and is not a point, take distinct vertices $a,b$. After changing
signs and shifting all coordinate minima to zero, the two
nonnegative integer vectors have combined coordinate sum at
least $\|a-b\|_1\ge d$. Hence $w_\sigma(A)\ge d/2$.
Write $w$ for this measure with the sign fixed.

\begin{theorem}[Every exposed slice]\label{th:width}
Under the hypotheses of Definition~\ref{def:fiber} and the
monotone numerator condition of Theorem~\ref{th:main}, let
$K$ be obtained by any of the choices of $\beta$ in~\eqref{eq:K}.
Set
\[
     T=\left\lceil\frac{m}{d}\ln(8s^4)\right\rceil,\qquad
     B=1+\left\lfloor\log_2\left(\frac{2w(K)}{d}\right)\right\rfloor .
\]
For every sign vector,
\begin{equation}\label{eq:width}
                          \log_2|E|\le 2 B T .
\end{equation}
\end{theorem}

\subsection{Balancing a circuit using the measure}

Here is the required balancing argument. It follows the idea
of cutting a computation by degree. We include the details
for a measure on polytopes that need not equal formal degree.
Denote by $K_g$ the polytope at gate $g$, and put $w_g=w(K_g)$.
A directed path in this proof goes from a gate towards its
inputs. At a union gate permit both outgoing edges and label
them by the origin. At a Minkowski gate permit only the edge
to the child with larger $w$, breaking ties once. Label that
edge by the other child's polytope. Write $L_e$ for a label.
Along a permitted edge $e=(a,b)$,
\[
  w_a\ge w_b,\qquad
  w(L_e)\le w_a-w_b,\qquad w(L_e)\le w_a/2 .
\]

For each reachable pair $p,q$ take the convex hull $K_{p:q}$
of the union over permitted paths from $p$ to $q$ of the
Minkowski sums of their labels. The empty path contributes
the origin. One has
\[
        K_{p:q}+K_q\subseteq K_p,\qquad
        w(K_{p:q})\le w_p-w_q .
\]
The inclusion follows along a path and then by convexity.
Thus these auxiliary polytopes are lattice polytopes with
differences in $\ker H$ as well.

Give $K_g$ weight $w_g$ and $K_{p:q}$ weight $w_p-w_q$.
Everything of weight below $d/2$ is a point. Use the bands
\[
           [2^j d/2,2^{j+1}d/2),\qquad 0\le j<B .
\]
Two layers of unions suffice per band. Here a union takes the
convex hull of at most $2s$ alternatives, each a Minkowski sum
of at most three already available polytopes.

\medskip
\noindent\field{First layer}
For each $g$ in the band, use the union of
\[
                   K_{g:a}+L_e+K_b
\]
over permitted edges $e=(a,b)$ reachable from $g$ with
$w_a>w_g/2\ge w_b$. Every path from $g$ to a leaf crosses
this level once. At a Minkowski gate the whole contribution
of the other child is in the label. At a union gate the
two alternatives are allowed. Distributing Minkowski sums
over convex hulls proves equality with $K_g$. All three
weights are at most $w_g/2$ and therefore lie below the band.

\medskip
\noindent\field{Second layer}
For $K_{p:q}$ in the band take the union of
\[
                    K_{p:a}+L_e+K_{b:q}
\]
over permitted edges on paths from $p$ to $q$ crossing
$w_a>(w_p+w_q)/2\ge w_b$. Each path has just one such crossing,
and any compatible initial and terminal paths concatenate.
The two auxiliary weights are at most $(w_p-w_q)/2$.
The middle label has weight at most $w_p-w_q$, so the first
layer has supplied it if needed. This finishes the construction.

\subsection{One batch of coordinates per layer}

Take the successive coordinate faces with signs preserving
at least half the witnesses, as in Lemma~\ref{lem:depth}.
Suppose the earlier layers have collapsed to points. A surviving
alternative in each union of the next layer is now a point,
since it is a sum of earlier points. Each pair of distinct
such points in a common union differs in at least $d$ places.
There are at most $s+s^2$ objects and at most $2s$ alternatives
per object, hence at most $4s^4$ pairs to consider.

With $T$ independent uniform coordinates the probability of
missing any fixed difference is at most $\exp(-Td/m)$.
By a union bound some batch meets every difference. Fix such
a batch and impose its coordinates successively, choosing the
signs by the current witnesses. Two alternatives still present
at the end must have agreed at every selected coordinate,
regardless of the signs. Each union has therefore collapsed.
The choice of a new batch can depend on all earlier face
restrictions. The bound just proved counts only the alternatives
at that step.

After $2BT$ choices the output is a point, so at most one
witness remains. Since the choices kept at least $|E|2^{-2BT}$
witnesses, this proves Theorem~\ref{th:width}.

\subsection{Degree and common factors}

For any signs, $w_\sigma(K)\le m+w_\sigma(R_\beta)$.
For the all-positive sign, $w_+(K)\le\deg P$ and
$w_+(R_\beta)\le\deg Q$. These inequalities hold under
projection and face restriction since the exponents are
nonnegative. With $d=\Omega(m)$, $\log_2|E|=\Omega(m)$
and $m=\Omega(n)$ we obtain~\eqref{eq:trade}. More strongly,
if $s\le n^{O(1)}$, for every such $\beta$ and every $\sigma$
\[
                    w_\sigma(R_\beta)\ge n\,2^{\Omega(n/\log n)}.
\]

Suppose $P=G P_0$ and $Q=G Q_0$ where $P_0,Q_0$ are coprime.
Then $\Newt Q=\Newt G+\Newt Q_0$ even if some coefficients have
negative signs. For every objective the product of the two
leading forms is nonzero. Taking the same faces and projection
as above preserves the Minkowski sum. Thus on every indicated
slice, if $\deg Q_0$ is polynomial, the image of the common
factor $G$ must itself have
$w_+\ge n\,2^{\Omega(n/\log n)}$. A common monomial contributes
zero. This identifies the amount of nonmonomial cancellation
required in that case.

A positive rational circuit can be converted to a monotone
numerator and denominator by carrying a pair at every gate.
For $A/B+C/D$ use $(AD+BC,BD)$, for a product use $(AC,BD)$
and for a quotient use $(AD,BC)$. Sharing keeps size linear.
Repeated squaring can produce exponential degree in this
conversion. A small monotone circuit for a reduced numerator
does not follow by this argument.

\section{One family with the exact decision quantifiers}
\label{sec:target}

We now complete all three assertions of Theorem~\ref{th:main}.
Use independent blocks of coordinates, each occupying at most
a third of the length budget, and pad any remaining coordinates
with zeros. Take the Cartesian product of their binary families.
All blocks are nonempty. Keeping the positions of one block
and projecting away the others gives exactly that block.
Equivalently one can set every other input price to one for
the support calculation. Use the family of Section~\ref{sec:checks}
for the first block. It supplies the preceding depth, formula
and degree lower bounds.

\subsection{Many faces with a simple generating rule}

Take $u$ bits $x$ and record the binary digits of $|x|_1^2$.
Include also a unique trace computing the latter by a linear-size
bounded-fan-in Boolean circuit. To obtain such a circuit, start
with the $u$ individual bits in a column of weight one. Turn
three bits of the same weight into a sum bit of that weight and
a carry of twice that weight. Every operation decreases the
number of live bits by one. Stop when at most two remain per
column and add the resulting two words. All columns have
weight at most $u$, since the total capacity by positional
weight is conserved by the three-to-two replacement. Squaring
the final word uses $O(\log^2(u+2))$ more gates by ordinary
binary multiplication. Fan-out can be made bounded by copying
along trees with linear total overhead. The local gate truth
tables give a bounded-width, bounded-occurrence CNF, with one
trace for each $x$. We can take $u=\Theta(n)$ by a fixed
choice of constants.

Project away the internal trace. For any permutation of the
$u$ positions assign coefficient $-(2i-1)$ to its $i$th
position. Assign the ordinary binary place values to the
square output. Among words of weight $j$ the best choice is
exactly the prefix of length $j$. Its score is
\[
                        j^2-\sum_{i=1}^j(2i-1)=0.
\]
Thus all prefixes, and only the prefixes, are maximizers.
The maximizing set recovers the permutation, so the support
function has at least $u!$ distinct maximizing faces.

For a signed tropical circuit with $a$ maxima, record at
each maximum whether the first argument is smaller, equal
or larger. Each fixed record describes a relatively open
convex polyhedral set of objectives where all wires are affine.
This follows by deciding the maxima in order and imposing
linear equalities and strict inequalities. On such a set
the maximizing face of the output support function is fixed.
Indeed the difference between the output and the score of a
particular vertex is affine and nonnegative. If it vanishes
anywhere on the relatively open set it is identically zero
there. Consequently
\[
                       3^a\ge u!,\qquad a=\Omega(n\log n).
\]
Minimum gates, if present, count as maxima after negation.
This counting argument also applies to the addition gates
of positive rational circuits by the limit in Section~\ref{sec:depth}.
The square example by itself admits efficient optimization
by sorting.

\subsection{A total verifier with an acceptance bit}

Fix the SAT encoding and use a deterministic polynomial-time
predicate $V(x,r)$ on $l$ input bits with a specified polynomial
number of witness bits. Reject invalid encodings. Choose ordinary
assignment witnesses, requiring any padding to be zero.
For each $l$ construct a bounded-fan-in, bounded-fan-out Boolean
circuit for this predicate by unrolling the verifier and using
copy gates. Use as the third block the graph of its full
computation on \emph{all} pairs $(x,r)$, including its output
bit. Each local gate again has constant-size CNF constraints.
There is one trace per pair even when the answer is no.

Take a strictly increasing polynomial budget $p(l)$ including
inputs, all gates and padding. At total length $n$ use the
largest $l$ with $p(l)\le\lfloor n/3\rfloor$ and fill unused
places with zeros. If a block cannot yet be used, fill it
with zeros. The entire construction is uniform in polynomial
time. The number of words is exactly two to the number of free
input bits in the three blocks, so its binary representation
is easy to compute.

Given any $x$ of length $l$, use $n=3p(l)$ and assign integer
prices in the logarithmic objective as follows. Give position
$i$ in the verifier input coefficient $2(2x_i-1)$, the acceptance
bit coefficient one, and all other coordinates zero.
The best input must be $x$ because changing it loses at least
two. The optimum is $2|x|_1+\mathrm{SAT}(x)$. Thus uniform
polynomial-size circuits at any finite factor give a single
deterministic polynomial-time decision algorithm by taking the
tropical limit and evaluating on these integers. Binary additions
and subtractions increase the needed bit length by at most one
per gate. Finitely many small cases can be included directly.

Conversely, if $\mathsf P=\mathsf{NP}$, Study~005,
Theorem~1.2~\cite{Study005}, supplies uniform positive rational
approximation to log error $1/2$ for these polynomial-time
membership families. This suffices for factor two.
Polynomial-time uniformity here means an algorithm that outputs
the circuit, including its binary rational constants, in time
polynomial in the dimension. The decision implication absorbs
all fixed factors in a bound $(|x|+2)^k$ for a single integer $k$.
This completes the proof of Theorem~\ref{th:main}.

\subsection{The original assignment encoding}

The first block's results also transfer directly to the
dummy-augmented family of Study~005 for an assignment verifier.
Encode the CNF from Section~\ref{sec:checks}. At the input of
that family fix this particular satisfiable formula by the signs
of its bits, give the acceptance flag coefficient one and all
witness positions zero. Its accepting assignments strictly
outscore every other encoding and the dummy. Project to the
graph's assignment variables, ignoring zero padding and any
uniquely constrained auxiliaries. Then expose the desired fiber
as before. This argument requires a verifier with the assignment
coordinates present.

For binary variable indices a linear-clause fixed-width formula
uses $O(m\log(m+2))$ bits. With input length $l$ and witness
budget $O(l^c)$ for $c\ge1$, the dimension $M$ of the encoded
family is $O((m\log(m+2))^c)$. Hence the linear-depth bound and
the right hand side of the degree tradeoff hold with
$\Omega(M^{1/c}/\log(M+2))$ in place of $\Omega(n)$ along the
corresponding lengths. Unused dimensions containing only the
dummy do not carry that conclusion.

\section{What remains open}

Two features of a candidate polynomial-size circuit are now
necessary. It must reuse computations enough to have exponentially
many paths, and its monotone representation after clearing
divisions must contain exponentially large variation up to the
logarithmic loss in the exponent. The circuit can meet both
requirements in principle by repeated use of the same intermediate
polynomials. Even a very small reduced denominator would leave
the possibility of a large common factor in that representation.

The central missing assertion is the following. For the single
family of Section~\ref{sec:target}, for every deterministic
polynomial-time circuit constructor, some length and some
strictly positive input violate the factor-two bound or the
constructor fails to produce a valid circuit. By the decision
equivalence, proving this assertion would settle $\mathsf P$
versus $\mathsf{NP}$ in the negative. A stronger, nonuniform
superpolynomial size bound would also suffice. We have neither
conclusion.

There is a reason to consider the two circuits in a quotient
jointly. Study~005~\cite[Theorem 1.3]{Study005} constructs one polynomial with a small
monotone circuit whose power, with a coordinate adjustment if
needed, can serve as numerator for every binary family at a given dimension and precision, allowing unrestricted
denominator \emph{size}. Its degree can be very large.
Consequently the restriction on the other circuit will matter
in any argument based on numerator complexity alone.

\section{Comparison and verification}\label{sec:checksfinal}

\noindent\field{Depth and degree}
The model matters for both parts of the bound.
Depth results for integer-weight ReLU networks~\cite{HHL}
count layers of a different kind. Monotone tropical circuits with
positive scaling~\cite{HS} and monotone or input convex
networks~\cite{Bakaev} restrict the signs or the positions of weights.
Here arbitrary signed binary affine operations are allowed in the
support computation and count toward depth. The bound concerns real
inputs. Krishnan and Mossel~\cite{KM} consider binary inputs.

\medskip
\noindent\field{What supplies the lower bounds}
The graph and the local checks use the constructions of
Reingold et al.~\cite{RVW} and Sipser and Spielman~\cite{SS}.
The key step in Lemma~\ref{lem:depth} is to preserve a large binary
summand while forcing other parts of the exposed face to collapse.
For Theorem~\ref{th:width} we adapt the circuit balancing idea of
Valiant et al.~\cite{VSBR} to a projected width measured on the
exposed slice. This accounts for common factors in the displayed
quotient. The verifier in Section~\ref{sec:target} is used for
the decision equivalence. Neither lower bound depends on the
construction of an approximation circuit in Study~005.

\medskip
\noindent\field{Verification}
A separate implementation in
\texttt{code/verify.py} tested 144 combinations
of shared circuits and weights. It checked 3,414 gate decompositions,
14,142 path decompositions, 540 layer restrictions and 500
objective steps. These finite checks supplement the proofs.
The Lean calculation in Section~\ref{sec:depth} is independent
of these experiments.

\medskip
\noindent\field{Materials}
The \href{https://github.com/bugduino/astra-papers/tree/main/papers/006-depth-and-degree}{study directory}
contains the source, reproducible checks, a guide to the Lean statements
and further notes on prior work.

\end{document}